\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\newcommand{\one}{\mathbf 1}

\definecolor{sea}{HTML}{13536F}
\definecolor{rust}{HTML}{9D421C}
\definecolor{pale}{HTML}{E4EFF0}
\microtypesetup{expansion=false}
\allowdisplaybreaks[2]
\newcommand{\C}{\mathbb C}

\newcommand{\ini}{\operatorname{indeg}}

\hypersetup{pdftitle={Negative Schur coefficients for convex curves and products of Haiman ideals},pdfauthor={Eren Ercan}}
\title[Negative Schur coefficients for convex curves]{Negative Schur coefficients for convex curves and products of Haiman ideals}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{28 December 2026}
\hypersetup{pdftitle={Negative Schur coefficients for convex curves and products of Haiman ideals},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
We disprove the positivity conjectures of Negu\c{t}, Blasiak--Haiman--Morse--Pun--Seelinger and Galashin--Lam. For convex curves of width at least seven with sufficiently separated positive integral rises, every Schur component of the normalized monotone link symmetric function has both signs. The proposed comparison with Khovanov--Rozansky homology fails even for algebraic links. For each $n\ge7$ and every fixed strictly decreasing sequence of positive integers of length $n$, the generalized $q,t$-Catalan polynomial has a negative coefficient at all sufficiently large integral dilations. Already at seven boxes the coefficient of $q^{241}t^{241}$ is $-1860$ for exponents $105,90,75,60,45,30,15$. We also disprove both of Turner's proposed Hilbert series and the proposed product formula for generalized Haiman ideals. At 22 points a Jacobian of ratios of alternating determinants has rank 41. For every $n\ge22$ and each such sequence, the minimum degree of the product exceeds that of the intersection by at least a linear function of the dilation with positive slope.
\end{abstract}
\maketitle
{\small\tableofcontents}
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}lXl@{}}
\toprule
Range & Obstruction & Proof\\\midrule
$n\ge7$ & A negative sum of coefficients of one total degree in the Catalan polynomial & \S\ref{angular}\\
$n\ge7$ & Both signs on each Schur label for convex curves & \S\ref{links}\\
$n=7$ & A specified negative coefficient and a polynomial for the degree sum & \S\ref{seven}\\
$n\ge22$ & The first possible degree of the alternant product is too large & \S\ref{jac}\\
$24\le n\le27$ or $n\ge29$ & Even the proposed ideal series has a negative sum in one total degree & \S\ref{angular}\\
\bottomrule
\end{tabularx}
\end{center}

\section{The conjectures}
For a standard Young tableau $T$ of size $n$ put $z_i=q^{x_i}t^{y_i}$ if $i$ has column $x_i$ and row $y_i$, counted from zero. For $a_1>\cdots>a_n>0$ write
\begin{align}
  W_T&=\prod_{j=2}^n(1-z_j^{-1})^{-1}
       \prod_{i<j}\frac{(1-z_i/z_j)(1-qtz_i/z_j)}
                         {(1-qz_i/z_j)(1-tz_i/z_j)},\notag\\
 F_a&=\sum_T z^a W_T\prod_{j=2}^n(1-qtz_{j-1}/z_j)^{-1},&
 H_a&=\frac{\sum_T z^a W_T}{(1-q)^n(1-t)^n}.\label{two}
\end{align}
Omit every identically zero factor $1-1$ before any specialization. Since $z_1=1$, the first exponent is immaterial. The polynomial $F_a$ is $F(a_2,\ldots,a_n)$ of Gorsky, Hawkes, Schilling and Rainbolt \cite[Proposition 2.1]{G}. They give the Tesler expansion and prove positivity through four boxes. Negu\c{t}'s conjecture \cite[Conjecture 2.3]{G} predicts nonnegative coefficients for decreasing sequences.

\begin{maintheorem}\label{neg}
For every $n\ge7$ and every such $a$, $F_{ra}$ has a negative coefficient for every sufficiently large integer $r$. At seven boxes,
\[
 [q^{241}t^{241}]F_{(105,90,75,60,45,30,15)}=-1860.
\]
\end{maintheorem}

This also disproves the convex-path Schur positivity conjecture of Blasiak, Haiman, Morse, Pun and Seelinger \cite[Conjecture 7.1.1]{BHM}. Indeed use $b=ra$ and heights $s_i=\sum_{j>i}b_j$ in their algebraic condition. Their \S7.2 identifies $F_b$ with the one-row coefficient of $\omega(D_b\cdot1)$, in degree $|b|$. This concerns the extension from lines to convex curves. It also answers negatively the remaining positivity question for $C_{\mathbf a(f)}$ in \cite[\S7, footnote 3]{P}: every decreasing list after the first exponent occurs there by their Theorem 1.3(ii). Theorem~\ref{all} below treats every Schur label in the monotone link symmetric function, which has degree $n$.

In $R=\C[X_1,Y_1,\ldots,X_n,Y_n]$ let $P_{ij}=(X_i-X_j,Y_i-Y_j)$ and let $J_k$ be the ideal generated by all alternants in the first $k$ pairs. Put $a_{n+1}=0$ and write
\[
 I_a=\bigcap_{i<j} P_{ij}^{a_j},\qquad
 B_a=\prod_{k=2}^n J_k^{a_k-a_{k+1}}.
\]
These are Turner's ideals after reversing the labels, so that $d_i=a_{n+1-i}$. His Conjecture 1.10 \cite{T} identifies $H_a$ and $F_a$ with the Hilbert series of $I_a$ and of $I_a/R_+I_a$ respectively. His Conjecture 1.13(2) asserts $I_a=B_a$. The equal-power result is Haiman's \cite{H}. Each alternant vanishes on the corresponding diagonals, hence $B_a\subseteq I_a$.

\begin{maintheorem}\label{product}
For every $n\ge22$ and every strictly decreasing positive integral $a$ one has
\[
      \ini B_{ra}-\ini I_{ra}\ \longrightarrow\ +\infty
\]
at least linearly in $r$. For $n=22$ and $a=(22,21,\ldots,1)$ the difference is at least $\lfloor r/r_0\rfloor$ with $r_0=42\cdot1328^{40}$. Both series in \eqref{two} miss the lowest nonzero degree of the corresponding modules for $ra$ as soon as the difference is positive.
\end{maintheorem}
Here $\ini$ denotes minimum total degree. Thus the two assertions of Conjecture 1.10 and the product assertion of Conjecture 1.13 fail. Theorem~\ref{neg} already disproves the generator formula in seven boxes.

In fact all four assertions fail on the same lists. For $n\ge22$ take $ra$ as in Theorem~\ref{product}, with $r$ sufficiently large. To see how far $I_{ra}$ is from freeness over $\C[Y_1,\ldots,Y_n]$, partition the indices into blocks of eight and a remainder. Localize at the prime generated by differences of $Y$'s within blocks. By \cite[Theorems B, D and O]{AS} the projective dimensions add, and each full block contributes two since every gap and the last weight are at least two. If at least six indices remain, use six of them as another block to gain one more. Thus the projective dimension is at least $2\lfloor n/8\rfloor$, with a further unit for remainders six and seven. The same lists give impure affine Springer fibres by \cite[Theorem A]{AS}.

The dilation bounds in the opening table concern sufficiently large $r$. We use the same ordering of the monomials $1,X,Y,X^2,XY,Y^2,\ldots$ in both arguments. For the tableau sum it minimizes the weight of every prefix. For the ideals it gives the alternating determinants of least degree.

\section{The first degrees of the tableau sums}\label{angular}
Use $q=s$, $t=su$. The coefficient of $s^k$ is taken first with $u$ indeterminate. Write $h_i=x_i+y_i$. Let $h_i^*$ be the nondecreasing list of total degrees of all plane monomials, stopped after $n$ entries. Put
\[
 m_k=\sum_{i\le k}h_i^*,\qquad
 D=\sum_i a_i h_i^*=\sum_{k=2}^n (a_k-a_{k+1})m_k.
\]
Each prefix of a tableau uses distinct monomials, so $\sum_i a_i h_i\ge D$, with equality exactly when $h_i=h_i^*$ throughout. Call these tableaux minimal. Within each total degree the boxes can be taken in any order.

\begin{lemma}\label{ord}
Both sums at $ra$ start in total degree at least $rD$. In degree $rD+j$ for $0\le j<r$, only minimal tableaux contribute.
\end{lemma}
\begin{proof}
A pair $i<l$ contributes order $-1$ to $W_T$ when $h_l-h_i=1$, and zero otherwise. Indeed a factor $1-s^e u^f$ has order $\min(0,e)$, including the omission convention when both exponents vanish. For fixed $l$ there are at most $h_l$ boxes of degree $h_l-1$. The inverse factor at $z_l^{-1}$ contributes $h_l$. This proves nonnegative order, with equality for a minimal tableau. The extra inverse factors of $F$ have nonnegative order and order zero on a minimal tableau. Strict decrease and integrality give the gap.
\end{proof}

Write $n=\binom{d+1}2+p$ with $1\le p\le d+1$ and $d\ge3$. In block $l$ of the minimal list there are $p_l=l+1$ entries for $l<d$ and $p_d=p$. Define
\begin{align*}
 L&=\binom{d+1}3+p(d+1)-\binom{p+1}2,\qquad
 B=\binom d3+\binom{p-1}2,\\
 U(s)&=(1-s)^{L-n+1-B}(1-s^2)^B .
\end{align*}
Let $a^{(l)}$ be the list of exponents of $a$ in block $l$, padded by zeros to length $l+1$. Put
\[
 C_a=\prod_{l=0}^d
 \prod_{\substack{1\le i<j\le l+1\\i\le p_l}}
              \frac{a^{(l)}_i-a^{(l)}_j}{j-i}>0 .
\]

\begin{proposition}\label{limit}
For each fixed $j\ge0$ and $r>j$ the coefficient of $s^{rD+j}$ in $F_{ra}(s,s)$ is a polynomial in $r$ of degree at most $L$. Its coefficient of $r^L$ is
\[
                  C_a[s^j]U(s).
\]
For $H_{ra}(s,su)$ take the constant Laurent coefficient at $u=1$ of the corresponding coefficient in $s$. The same assertion holds with $U(s)$ replaced by
\[
            U(s)(1-s)^{d-2n}(1-s^2)^{n-1-d}.
\]
\end{proposition}

\begin{proof}
After removing $z^{ra}$ denote the remaining tableau weight in the $F$ sum by $W$. We compute its leading Laurent term at $u=1$ for a minimal tableau. The factors of $s$-degree zero control the pole. The other factors, including the monomials extracted in reversing negative powers of $s$, have the same value at $u=1$ for all orders of the boxes in a given degree.

In block $l$ let $y_1,\ldots,y_{p_l}$ be the selected row indices in their chosen order, with indices local to this block. The factors whose $s$-exponent is zero give
\begin{equation}\label{weyl}
    \frac{\prod_{i<j\le p_l}(1-u^{y_i-y_j})}
         {\prod_{j\le p_l}\prod_{0\le h\le l,\ h\ne y_j}(1-u^{h-y_j})}.
\end{equation}
Indeed the block one degree earlier contributes $h=0,\ldots,l-1$ and $h=1,\ldots,l$ in the denominator. The block two degrees earlier cancels one copy of $1,\ldots,l-1$. The numerator comes from pairs in the block. The pole order is $\sum_{i=1}^{p_l}(l+1-i)$, giving $L$ in all. The signs from negative powers of $s$ cancel for each new box of degree $l\ge1$, since their number modulo two is $1+l+(l-1)$.

For clarity we compute the remaining factor at $u=1$. Put $N_j=\sum_l p_lp_{l+j}$ for $j>0$, using zero outside the list, and $N_0=\sum_l\binom{p_l}2$. A gap $j$ supplies exponents $1,1,-2$ at $|j|,|j-2|,|j-1|$ respectively in the factors $1-s^i$, omitting zero indices. Subtract $p_i$ at each $i>0$ for the one-box factors and subtract $d,n-1-d$ at $1,2$ for the successive pairs. For $i\ge3$ the exponent is
$N_i-2N_{i+1}+N_{i+2}-p_i=0$ by shifting the indices. At $2$ it is
$N_0+N_2-2N_3+N_4-p_2-(n-1-d)=B$.
The sum of the exponents is $L-n+1$. Indeed each pair has total exponent zero before omissions, the omitted $1-1$ factors have net exponent $-(n-1)$ since each noninitial cell has one more immediate predecessor than northwest diagonal predecessor, and the factors in \eqref{weyl} contribute $-L$. The two lists of inverse factors subtract $2(n-1)$. Thus the remaining factor is $U(s)$. Removing the successive pairs and inserting the prefactor in $H$ gives the second formula.

Only $u^{r\sum a_i y_i}$ depends on $r$ after taking out $s^{rD}$. The constant Laurent coefficient at $u=1$ therefore has degree at most $L$ in $r$, and the term of degree $L$ uses only the leading poles computed above. To sum these terms, replace $W$ by $U(s)$ times the product of \eqref{weyl}. For each block the sum of \eqref{weyl} times $u^{r\sum a_i^{(l)} y_i}$ is
\[
             s_{r a^{(l)}}(1,u,\ldots,u^l).
\]
This is the alternant formula, grouping permutations of the unused letters and cancelling one directed factor for each selected pair. At $u=1$ the Weyl dimension formula gives leading term of degree $\sum_{i\le p_l}(l+1-i)$ with the stated leading coefficient. The coefficient of $F$ is regular there by polynomiality \cite{G}. All operations can be made modulo $s^{j+1}$ after the initial power has been removed.
\end{proof}

\begin{proof}[Proof of the general assertion in Theorem~\ref{neg}]
Here $L>n-1$ for $n\ge7$. For fixed $d$ the difference is concave in $p$ and the smaller endpoint value is $\binom{d+1}3-\binom{d+1}2+d$ at $p=1$ or $p=d+1$. Thus $U(s)=(1-s)^{L-n+1}(1+s)^B$ is a polynomial with constant term one and value zero at one. Some coefficient is negative. Fix such a degree $j$ and apply Proposition~\ref{limit}. A negative sum over all bidegrees of that total degree implies a negative coefficient.

For $H$ the same reasoning works when $L>2n$, including $24\le n\le27$ and every $n\ge29$, by the endpoint test. Indeed the degree sums can be evaluated at $u=1$. To see regularity, in each minimal block clear the factors of exponent zero using \eqref{weyl}. The coefficients of the other factors are Laurent polynomials in the chosen letters $u^{y_i}$ and in $u$, with the same formula for all choices. For the comparisons with the two preceding complete blocks use the full lists, retaining the omitted factors only in \eqref{weyl}. The sum of each Laurent monomial divided by the directed factors is an alternant quotient, regular when all letters are one. This proves the assertion in the table for the initial degrees.
\end{proof}

\section{An explicit negative coefficient}\label{seven}
Take $a=(7,6,5,4,3,2,1)$. Here $D=32$, $L=7$ and $U(s)=1-s^2$. For $r\ge3$ one has
\begin{equation}\label{exp}
 [s^{32r+2}] F_{ra}(s,s)=
 -\frac{(r+1)(r+2)}6
 (r^5-7r^4-182r^3-639r^2-751r-273).
\end{equation}
In particular $r=20$ gives $-27\,189\,239$. For $r=15$ we can already use a single bidegree.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.91,font=\small]
\foreach \b/\w in {0/711186,1/{-925473},2/214314,3/{-1887}}{
 \begin{scope}[shift={({3.94*\b},0)}]
 \foreach \d/\c in {0/sea!40,1/sea!25,2/sea!10}{
  \foreach \y in {0,...,\d}{
   \draw[draw=sea,fill=\c] ({.6*(\d-\y)},.6*\y) rectangle ++(.6,.6);
  }}
 \draw[draw=rust,fill=rust!19] ({.6*(3-\b)},.6*\b) rectangle ++(.6,.6);
 \node[text=rust] at ({.6*(3-\b)+.3},.6*\b+.3) {$7$};
 \node at (1.2,-.48) {$\w$};
 \end{scope}}
\end{tikzpicture}
\caption{Contributions to $q^{241}t^{241}$. There are twelve orders of the first six boxes for each position of box seven. The first box is at the lower left.}\label{pic}
\end{figure}

Here are details to reproduce both calculations. By Lemma~\ref{ord} it suffices to take the $48$ tableaux of Figure~\ref{pic}. Use the lists of row indices
\[
      (0),\quad \sigma(0,1),\quad \tau(0,1,2),\quad (y),
       \qquad 0\le y\le3 .
\]
In \eqref{two} write each factor as $(1-s^i u^h)^e$, $e=\pm1$. For $(i,h)<(0,0)$ in lexicographic order remove $(-s^i u^h)^e$ and reverse the two exponents. Accumulate the removed monomials together with $z^{ra}s^{-32r}$. For $i>0$ use the following expansions modulo $s^3$:
\[
 \begin{array}{c|l}
 i=1&1-e s u^h+\binom e2s^2u^{2h}\\
 i=2&1-e s^2u^h\\
 i>2&1 .
 \end{array}
\]
For $i=0$ retain the rational factors. For $y=0,3$ their combined denominator is
$(1-u)^4(1-u^2)^2(1-u^3)$ and for $y=1,2$ it is
$(1-u)^5(1-u^2)^2$. After taking $[s^2]$, each division by $1-u^h$ replaces coefficients $c_j$ in increasing order by $c_j+c_{j-h}$, starting below the least exponent. For $r=15$ at $j=241$ this gives, in order,
\[
           711186-925473+214314-1887=-1860 .
\]
To check \eqref{exp} the degree bound in Proposition~\ref{limit} requires only eight values. Sum the coefficients of the quotient for $r=3,\ldots,10$ to obtain
\[
       45050,\ 129585,\ 308021,\ 638316,\ 1191204,\ 2043975,\
       3269695,\ 4921026 .
\]
The accompanying file \texttt{tableaux.py} performs the divisions and also evaluates the original sum over every standard tableau by a separate recurrence.

\section{Convex curves and every Schur coefficient}\label{links}

For this section let $b_1>\cdots>b_n>0$ be integers and put
\[
        \delta=\min(b_1-b_2,\ldots,b_{n-1}-b_n,b_n),
        \qquad D_b=\sum_i b_i h_i^* .
\]
We let $\delta$ grow without any upper bound on the ratios of the differences. For $S\subseteq\{1,\ldots,n-1\}$ take the polygonal curve $C$ from $(0,0)$ to $(n,|b|)$ with heights
\[
        C(n-i)=\sum_{j>i}b_j+\theta_i,\qquad
 \theta_i=\begin{cases}0&i=0,n\text{ or }i\in S,\\
                        1/4&\text{otherwise}.\end{cases}
\]
The slopes in order from the left are positive and strictly increasing. Thus $C$ is convex, and hence $\mathbb Z$-convex in \cite[Definition 1.12]{GL}. Its floor differences read from the right are $b_i$, and the internal lattice points occur precisely at $i\in S$ in that indexing.

\begin{maintheorem}\label{all}
For every fixed $n\ge7$ and all sufficiently large $\delta$, for \emph{every} $S$ and \emph{every} $\lambda\vdash n$, the series
\[
          \left\langle s_\lambda,\frac{F_C}{(1-t)^{|S|}}\right\rangle
\]
of Galashin and Lam \cite[(1.11), (1.15)]{GL} has both positive and negative coefficients. The absolute values of negative coefficients are unbounded. With $S$ full these are algebraic links and equation (1.17) of \cite{GL} fails. For example, with $b=(350,300,250,200,150,100,50)$ and $S$ full,
\[
       [q^{802}t^{802}]\left\langle s_7,\frac{F_C}{(1-t)^6}\right\rangle
                        =-1\,528\,160\,273 .
\]
\end{maintheorem}

This disproves Conjectures 1.13 and 1.23 of \cite{GL}. It also rules out the statistic in their Problem 7.15 by taking $S$ empty. Mellit's earlier example in \cite[Appendix A.3]{GL} disproves the homology comparison for a convex curve and exhibits failure of unimodality. Here negativity occurs in the symmetric function itself, including on the algebraic family.

\subsection{The weights at the last degree}
Write $T_\nu=\prod_{(x,y)\in\nu}q^xt^y$. The tableau formula \cite[(7.7), Proposition 7.11]{GL} inserts the factor
\begin{equation}\label{ins}
 \frac{\omega\widetilde H_{\nu}[X;q,t]}{T_\nu}
             \prod_{i\in S}\frac{1-qt z_i/z_{i+1}}{1-t},
              \qquad \nu=\operatorname{sh}(T),
\end{equation}
in the summands for $F_b$ in \eqref{two}, giving the normalized symmetric function. Here $\omega$ conjugates the Schur labels. In particular the one-row coefficient removes the Macdonald fraction, since the sign coefficient of $\widetilde H_\nu$ is $T_\nu$. For $S$ empty this recovers $F_b$.

For minimal tableaux, the shape consists of all degrees below $d$ and $p$ monomials of degree $d$. We need two properties of
$g_{\lambda,\nu}(q,t)=\langle s_\lambda,\omega\widetilde H_\nu\rangle$:
\begin{enumerate}
\item $g_{\lambda,\nu}(s,s)=g_\lambda(s)$ is independent of the selection. It is nonzero and has nonnegative coefficients.
\item For the selections $y_1,\ldots,y_p$ from the last block, $g_{\lambda,\nu}(s,su)$ is given by a single Laurent polynomial in $s,u,u^{y_1},\ldots,u^{y_p}$, symmetric in the last $p$ letters.
\end{enumerate}
Indeed the degree-$d$ quotients with all higher terms killed form the Grassmannian of $p$-dimensional quotients of the binary forms of degree $d$. Restrict the Procesi bundle to this Grassmannian and take the $\lambda'$ multiplicity bundle. Its torus characters at the coordinate quotients are the indicated polynomials by Haiman \cite[\S3.7]{H}. Scalar dilation fixes the connected Grassmannian pointwise, so its weight multiplicities are constant. At one the dimension is the dimension of $[\lambda]$ by the regular representation.

For the second assertion let $K,Q$ be the universal kernel and quotient. On the product of two Grassmannians the map $K_1\to Q_2$ cuts out the diagonal regularly, as is seen in graph coordinates. Tensor its Koszul resolution with the given bundle on the first factor and take the alternating direct image on the second. Decomposing exterior powers of $K_1\otimes Q_2^*$ by the exterior Cauchy identity expresses the bundle class as a sum of Schur functors of $Q^*$ with virtual torus characters as coefficients. Restriction at a coordinate quotient gives precisely the claimed polynomial, since the quotient weights are $s^d u^{y_i}$. This proof also allows dual weight conventions by inversion.

\subsection{Independent gaps}
Let $v$ count the indices $i\in S$ with $h_i^*=h_{i+1}^*$. Let $W(b)$ be the product of the ordinary Weyl dimensions at the padded blocks $b^{(l)}$ of the earlier proof. For each fixed $j\ge0$ we claim
\begin{equation}\label{limit2}
 \frac{[s^{D_b-m_n+j}]\left\langle s_\lambda,F_C(s,s)/(1-s)^{|S|}\right\rangle}
      {W(b)}
       \ \longrightarrow\ [s^j]U(s)(1+s)^v g_\lambda(s).
\end{equation}
Here and below a total degree is extracted first at $q=s,t=su$ and then evaluated at $u=1$. We verify regularity in the degrees in use.

In \eqref{ins} division by $T_\nu$ replaces $b$ by $b-\one$. Cancel the successive denominators indexed by $S$ before taking orders. The remaining inverse factors have nonnegative $s$-order, as do the Macdonald polynomial and $(1-t)^{-|S|}$. Thus nonminimal tableaux are excluded once $\delta>j+1$, by the prefix argument. For minimal tableaux remove $s^{D_b-m_n}$ and retain the factors \eqref{weyl} and the weights $u^{\sum b_i y_i}$. The rest, through order $j$, is a Laurent polynomial in $u$ and the selected letters of every block, with the same formula for all selections and orders. This follows by reversing negative exponents as in Proposition~\ref{limit}, using the second property above for the Macdonald term. The inverse monomial from $T_\nu$ in $u$ is included in this Laurent polynomial.

Each of its monomials shifts the exponents $b_i$ by fixed integers. Summing \eqref{weyl} over orders and selections now gives a product of Schur polynomials on $1,u,\ldots,u^l$, with these shifted highest weights and the remaining entries zero. They are partitions for sufficiently large $\delta$. In particular there is no pole at $u=1$. The dimension of each product divided by $W(b)$ tends to one, since each changed factor in the Weyl product has the form $1+O_{n,j}(1/\delta)$ in the ratio. Thus after division we simply evaluate the remaining Laurent polynomial at all letters equal to one. The successive factors in \eqref{ins} then give $1+s$ at an equal degree and $1$ at a jump of one. The other factors give $U(s)g_\lambda(s)$, proving \eqref{limit2}.

The right side comes from a nonzero polynomial vanishing at one. Its first nonzero coefficient is positive and some coefficient is negative. Both signs therefore occur eventually, simultaneously for the finitely many choices of $S,\lambda$. The sizes of the negative degree sums grow at least as a constant times $W(b)$. For unbounded individual coefficients one may take $b=r(n,n-1,\ldots,1)$, when $W(b)$ has order $r^L$ and each degree in question contains $O(r)$ bidegrees. This proves the sign assertion of Theorem~\ref{all}. Taking the one-row label with $S$ empty proves Theorem~\ref{neg} also for independently large differences.

\subsection{Algebraic links}
If $S$ is full, each edge has width one with integral rise. Thus $C$ is piecewise almost linear and the link is algebraic by \cite[Proposition 1.18]{GL}. In the plethystic specialization $X=A-A^{-1}$ the coefficient of $A^n$ is the one-row coefficient. Indeed the top power comes from evaluation on the single positive letter alone. By \eqref{limit2} that coefficient in the normalized superpolynomial has both signs. A monomial shift of the triply graded dimension series in \cite[(1.17) and footnote 2]{GL} cannot have both signs. This proves the assertion on homology. For the displayed value use the normalized one-row expression $(1-q)^7(1-t)H_b$. The calculation of \S\ref{seven} through order four gives the indicated coefficient and the degree-$1604$ sum $-105\,576\,313\,766$. Both direct and common-denominator computations are included in \texttt{tableaux.py}.

As a check on the labels beyond the first, take $b=1000(7,6,\ldots,1)$. The first seventeen degrees from $D_b-m_7=31989$ exhibit both signs on all $15$ partitions for all $64$ choices of $S$. The file \texttt{schur.py} computes the modified Macdonald polynomials by the filling formula \cite{HHL} and triangular Kostka inversion. It uses the common denominator $(1-u)^4(1-u^2)^2(1-u^3)$ and keeps seven derivatives in $u$ at one. In each of these $960$ computations the numerator vanishes to order at least seven, so division gives the degree sums over the integers.

\section{An obstruction to the product formula}\label{jac}
The least degree of a nonzero element of $J_k$ is $m_k$. Indeed alternating a monomial gives a determinant with distinct exponent pairs or zero. The first $k$ monomials give a nonzero determinant. Hence $\ini B_a=D$ by multiplication. The next lemma explains how independence of enough forms of degree $D$ forces the intersection to start earlier after passing to a multiple.

\begin{lemma}\label{divide}
Suppose $B_a$ contains $M=2n-2$ algebraically independent translation-invariant forms $f_i$ of degree $D$. Then $\ini I_{ra}\le rD-1$ whenever
\[
               \binom{r+M-1}{M-1}>\binom{rD+M-2}{M-2}.
\]
\end{lemma}
\begin{proof}
Translation-invariant polynomials form a polynomial ring in the $M$ differences from the first point. Choose a linear form $l$ in them outside all $P_{ij}$. The left side counts independent products of $r$ of the $f_i$, and the right side is the dimension in degree $rD$ after setting $l=0$. Some nonzero linear combination of products is divisible by $l$. Each $P_{ij}^{ra_j}$ is primary, since the two differences are independent linear coordinates. Division by $l$ therefore preserves all the vanishing orders.
\end{proof}

\subsection{The rank calculation}
Use the rational configuration
\[
          (X_i,Y_i)=(2^{i-1},3^{i-1}),\qquad 1\le i\le22.
\]
For a prefix of length $k$, write $k=\binom{d+1}2+p$ as above, now allowing $d=0,1,2$. Evaluate the monomials through degree $d$ on the prefix, increasing first by degree and then by $Y$-exponent. Write the evaluation matrix as $[A\mid C]$ with $A$ square of order $k$. It is invertible by the Vandermonde formula on $2^i3^j$. The last $p$ rows of $A^{-1}C$ consist of ratios of determinants of degree $m_k$. Each of these ratios replaces one monomial in the last block by an unused monomial of the same degree.

\begin{lemma}\label{rank}
Together these ratios have Jacobian rank $41$.
\end{lemma}
\begin{proof}
Translation changes each monomial only by terms of smaller degree. Thus the ratios are translation invariant and invariant under scaling, giving the upper bound. Here are the arithmetic details of a lower bound modulo $1000003$. For $V=X,Y$ let $A_V,C_V$ be the matrices obtained by evaluating the partial derivatives of the same monomials. For each $i$ take the last $p$ rows of
\[
     (A^{-1})_{*,i}\,(C_V-A_VA^{-1}C)_{i,*}
\]
as the column of derivatives at $V_i$, read in row order. This is the derivative of $A^{-1}C$ since only row $i$ varies. Append zero columns for points outside the prefix. Stack these rows over the successive prefixes. Gaussian elimination gives
\[
\setlength{\arraycolsep}{3.2pt}
\begin{array}{c|rrrrrrrrrrr}
 k&2&3&4&5&6&7&8&9&10&11&12\\\hline
 \text{rank}&1&1&3&4&4&7&9&10&10&14&17\\[2pt]
 k&13&14&15&16&17&18&19&20&21&22\\\hline
 \text{rank}&19&20&20&25&29&32&34&35&35&41
\end{array}
\]
Take the first column of each last block as the replaced column, using every unused column in order. These $41$ rows followed by the logarithmic derivative of the product of the initial determinants, omitting $X_1,Y_1$ and ordering all $X$ before all $Y$, have determinant $797486$ modulo the prime. The file \texttt{minors.py} checks the inverses and the ranks. It independently constructs a nonsingular minor using derivatives of the determinants. The modular lower bound lifts to characteristic zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{product}]
For $n=22$ let $f$ be the product of the initial determinants with their prescribed powers. Each ratio in Lemma~\ref{rank} multiplied by $f$ gives another form in $B_a$, since each power is positive. Pick $41$ independent differentials of ratios. They kill the infinitesimal dilation, on which $df$ gives $Df\ne0$. The product rule now gives $42$ independent differentials for the forms including $f$. The Jacobian criterion gives algebraic independence. For $D=664$ the inequality in Lemma~\ref{divide} holds at the stated $r_0$, since its two sides are bounded below and above respectively by $r^{41}/41!$ and $(2rD)^{40}/40!$ there.

For arbitrary strict $a$ on 22 points choose any $r_0$ satisfying the inequality. For $n>22$ first use only the powers at $k\le22$, keeping the increment $a_{22}-a_{23}$ at the end. Multiply the form of smaller degree so obtained by the initial determinants for the remaining powers. This meets every pair condition, including those involving the later points. Taking powers and using ordinary products for the remainder gives the lower bound $\lfloor r/r_0\rfloor$ for the difference. A form in the first nonzero degree survives modulo $R_+I_{ra}$. Lemma~\ref{ord} finishes both series comparisons.
\end{proof}

\medskip
\noindent\textbf{Question.} What is the smallest number of points at which the product formula fails? The companion paper \cite{O} proves the formula when the pair orders take at most two positive values in the nested list.

\end{document}